\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The optimal deterministic ratio for dynamic convex capital investment},pdfauthor={Joshua Wicoff},pdfsubject={A sharp online guarantee with arbitrary release dates}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}The optimal deterministic ratio for\\[3pt]dynamic convex capital investment\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}The optimal uniform deterministic competitive ratio for convex capital investment with arriving machines is four. The lower bound follows from static instances. For the upper bound we keep a lower bound on every offline plan's expenditure. A gap in the known purchase prices permits a short phase at a controlled price. When there is no such gap, the order of prices and production rates controls even machines that have yet to appear. The policy serves indivisible orders and pays full purchase prices.\par\endgroup

\sect{1}{The model and the bound}
On each integer day new machines are revealed before a single unit of demand must be served. Offers persist. A machine costs \(c\ge0\) to buy and \(p\ge0\) per unit produced, with unlimited capacity. A new purchase costs its full price regardless of earlier purchases. The online policy knows neither the horizon nor future offers. The offline optimum \(\OPT\) knows both but obeys the same release dates. Each finite input has finitely many offers and is feasible.

Convexity in the sense of Azar et al. [1, \S2] is the global order condition
\begin{equation}
 p_i<p_j\quad\Longrightarrow\quad c_i\ge c_j \tag{1}
\end{equation}
across all machines, even those released on different days. Price ties and rate ties are allowed. Azar et al. give a ratio of \(4+2\sqrt2\). Damaschke [2] studies, among other cases, a static menu and dynamic equal prices. Meng [3, \S7] leaves the general convex ratio between \(4\) and \(4+2\sqrt2\). In particular, the lower endpoint already follows from [3, Theorem 1.1 and Proposition 3.6] by restricting to static inputs.

\lead{Theorem}A deterministic policy has total cost at most \(4\OPT\) on every such input. No smaller constant holds uniformly over finite menus, even if all prices and rates are positive and all machines appear on day one.

The argument uses budget doubling, as in static capital investment, and a within-day simulation as in [3]. The central issue is what a machine released during a phase could do to the offline cost. We address that issue by testing for a gap in the menu present at the start of the phase. Section 4 gives a self-contained form of the known bidding lower bound.

\sect{2}{Virtual time and a lower bound on expenditure}
Identify day \(d\) with \([d-1,d)\). For accounting, spread the unit of production uniformly through the day. In an offline plan book purchases at day starts and use the chosen machine throughout each day. At a boundary measure spend before purchases at that instant. Day-end totals agree with the discrete plan. At a phase start \(s\), machines released at \(s\) are already known.
\newpage
A virtual policy buys a machine anew for every phase, even on repeats. Ties are broken deterministically. Start by buying a minimizer of \(c+p\) and serving day one with it. For a nonempty input put \(x=\min(c+p)\) on that day. If \(x=0\), keep this machine forever. Empty inputs need no purchases. Otherwise, at each subsequent phase start we maintain
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item every offline plan has spent at least \(x\),
\item virtual expenditure so far is at most \(2x\), and
\item at least one known price is at most \(x\).
\end{enumerate}
These statements hold at the end of day one. The third persists as \(x\) increases. Use the known menu at \(s\) to look for a price \(a\le x\) satisfying
\begin{equation}
 \text{no known price lies in }(a,a+x]. \tag{2}
\end{equation}
If there is one, take the largest such price. The three rules below specify an intended duration. A phase need only be simulated up to the end of the current day. Once a zero rate is selected the phase may continue forever.

\lead{A positive gap price}If \(a>0\), use the lowest rate at that price until production costs \(a\). A completed phase raises the bound to \(x+a\). Indeed, if the offline plan uses no faster machine in the phase, its production costs at least \(a\). A faster machine known at \(s\) costs strictly more than \(x+a\) by (1), the tie rule and (2), so even an earlier purchase suffices for the bound. A faster machine released later costs at least \(a\) in addition to the expenditure before \(s\). The virtual phase costs at most \(2a\) and preserves the second invariant.

\lead{A gap at zero}If \(a=0\), let \(m\) be the smallest positive known price, or infinity if there is none. Then \(m>x\). Run the best free machine until the end of the day or until its production costs \(m-x\), whichever comes first. At any elapsed production charge \(h\), the offline plan has spent at least \(x+h\). It either produced at no better rate or paid at least \(m\) for a faster machine. No further releases occur inside the day. The virtual total is at most \(2x+h\). Set the new bound to \(x+h\) on completion.

\lead{No gap}If no price satisfies (2), choose a known machine giving the longest duration on total budget \(2x\), including purchase. A zero rate at price at most \(2x\) gives infinite duration. Otherwise set
\[
 T=\max_{(d,q)\text{ known},\,d\le2x,\,q>0}\frac{2x-d}{q}.
\]
This is positive by the third invariant. Use the maximizing machine for \(T\) units, ignoring intervening releases for this choice. On completion set the new bound to \(2x\).
\newpage
\sect{3}{Why doubling works with future offers}
For finite \(T\) every known pair satisfies \(d+qT\ge2x\), including those with price above budget. We claim that every later pair satisfies
\[
 c+pT\ge x .
\]
Suppose otherwise. Then \(c<x\). A known price \(d\in(c,c+x]\) would have
\(qT\ge2x-d\ge x-c>pT\). Thus \(p<q\) and \(c<d\), contrary to (1). Hence this interval is empty. There is a known price at most \(x\), so one must be at most \(c\). For the largest such price \(a\), both \((a,c]\) and \((c,c+x]\) are empty of known prices. This gives (2), a contradiction.

Choose a machine of least rate among those actually used by the offline plan for positive duration during this phase. Its price plus its rate times \(T\) is a lower bound on its purchase charge plus \emph{all} phase production charges. If the machine was known at \(s\), this already gives \(2x\) in total spend. If it arrived later, both charges are additional to the earlier \(x\) and give at least \(x\) more. In either case doubling is justified. Virtual expenditure increases by at most \(2x\), preserving the invariants.

\lead{Stopping inside a phase}At every elapsed time in a positive gap or no-gap phase the virtual total is at most \(2x+2x\), while every offline total is at least \(x\). This also covers a terminal zero rate. A free wait has the stronger bound proved above. Thus at each completed day the cost is at most four times that of every offline plan on that prefix.

\lead{Finitely many decisions}On one day the menu is finite. If positive prices and rates occur, a completed positive gap phase lasts at least the smallest positive price divided by the largest rate. Every finite doubling phase lasts at least the initial positive \(x\) divided by that largest rate, by using any machine priced at most the current \(x\). A free wait ends the day or raises \(x\) to the smallest positive price, after which a gap at zero is impossible that day. Missing positive prices or rates simply remove the corresponding finite cases.

\lead{Indivisible implementation}At day start simulate just that day, excluding phase starts at its right endpoint. Among machines used for positive duration that day, choose one of lowest rate. Buy it only if no holding matches or beats it, then serve the whole order with a best holding. All machines used that day were available at day start. A phase carried from yesterday is already matched or beaten by a holding, by induction. Thus each real purchase can be charged to a virtual purchase on that very day. Production costs at most the day's virtual integral. This proves the upper bound using only information available when the unit is due. \fin

\newpage
\sect{4}{A static obstruction with strictly positive costs}
We include the argument to make the integer horizons and the quantifier over finite menus explicit. It uses the bidding obstruction underlying the static lower bound [3].

Fix \(1\le R<4\). Choose \(q>1\) and \(\varepsilon>0\) such that \(K=R(1+\varepsilon)q<4\). Take an integer \(L>q\) with \(\varepsilon L>K\). Write \(\delta=1-K/4\), choose an integer \(N>2+K/\delta\), then choose \(M\) a positive integer with \(q^M>K^N\). Release the entire menu on day one, with prices and rates
\[
 (c_i,p_i)=\big(q^i,\varepsilon(q/L)^i\big),\qquad 0\le i\le M .
\]
This satisfies (1) strictly. The menu is fixed before seeing any choices of the online policy.

\lead{Deadlines}On a single deterministic execution consider the prefixes of lengths \(H_i=L^i\). At \(H_i\) the offline plan using machine \(i\) throughout pays \((1+\varepsilon)q^i\). For \(i\ge1\), failure to buy any machine of index at least \(i\) by \(H_i\) incurs production costs alone of at least
\[
 L^i\varepsilon(q/L)^{i-1}=\varepsilon L q^{i-1}> R(1+\varepsilon)q^i .
\]
An \(R\)-competitive execution must therefore reach each index or higher by its deadline.

\lead{Records}Stop at the first purchase of index \(M\). Record the first price and every subsequent strict record price, ordering same-day purchases in any fixed way. Write \(b_j=q^{m_j}\) for these prices, \(1\le j\le J\), and \(S_j=\sum_{h=1}^j b_h\). By the first order, \(b_1\le R(1+\varepsilon)\le K\). For \(j\ge2\) the deadline for \(m_{j-1}+1\) forces record \(j\) by that prefix. Hence
\(S_j\le K b_{j-1}\).

Set \(z_j=S_j/b_j\). Then \(z_1=1\). Whenever another record follows, \(z_j<K\), \(b_{j+1}\le(K-z_j)b_j\) and \(z_{j+1}\ge K/(K-z_j)\). For \(0\le z<K\),
\[
 \frac K{K-z}-z=\frac{(z-K/2)^2+K(1-K/4)}{K-z}\ge\delta .
\]
If \(J>N\), then \(z_N\ge1+(N-1)\delta>K\), impossible. But now \(q^M=b_J\le K^J\le K^N\), also impossible. This establishes sharpness over finite menus. \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\refitem{1}Y. Azar, Y. Bartal, E. Feuerstein, A. Fiat, S. Leonardi and A. Ros\'en. \href{https://doi.org/10.1007/PL00009281}{On capital investment}. \emph{Algorithmica} 25 (1999), 22--36.
\refitem{2}P. Damaschke. \href{https://doi.org/10.1016/S0304-3975(02)00727-2}{Nearly optimal strategies for special cases of on-line capital investment}. \emph{Theoretical Computer Science} 302 (2003), 35--44.
\refitem{3}T. Meng. \href{https://arxiv.org/abs/2612.13287v1}{Multislope Ski Rental: The Deterministic Ratio Tends to 4, and How Fast}. Preprint, 8 December 2026.
\par\endgroup
\end{document}